\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}{Corollary}

\allowdisplaybreaks[2]
\hypersetup{pdftitle={Common maximizing indices for independent discrete samples},pdfauthor={Joshua Wicoff},pdfkeywords={concurrent extremes, ties, discrete maxima, leader probability}}
\title{\vspace{-1.2cm}\Large\bfseries Common maximizing indices for independent discrete samples}
\author{Joshua Wicoff\\[3pt]\small Independent Researcher\\[-1pt]
\small \href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}
\date{\small 31 December 2026\quad /\quad Preprint v1.0\quad /\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
\noindent In a sample of independent pairs with independent coordinates, what is the chance that some row attains both coordinate maxima, counting ties? If both marginal laws have full support on the positive integers, the lower limit is always zero. We give an exact formula for the upper limit in terms of atom masses and strict tails. The subsequential limits form an interval starting at zero. Every such closed subinterval of the unit interval occurs even when the two marginals are identical.
\end{abstract}
\noindent{\small\textbf{Keywords}\quad concurrent extremes, ties, discrete maxima, leader probability.\\
\textbf{2020 MSC}\quad 60G70, 60F99.}

\section{The leader event}
Let $(X_i,Y_i)$, $i\ge1$, be independent copies of $(X,Y)$, where the coordinates are independent and each law assigns positive mass to every positive integer and zero elsewhere. Among the first $n$ rows, a \emph{leader} is an index attaining both coordinate maxima. Write $a_n$ for the probability of at least one leader. Ties count, including repeated copies of the maximizing pair.

R\u{a}ducan et al.\ \cite[Proposition 1 and Remark 3]{rad} gave a finite formula and sufficient conditions for decay, and asked about the lower limit in the discrete setting. We answer that question and determine all subsequential limits. The distinction between ties and unique maxima matters here. With continuous marginals each maximizing index is uniform and the two indices are independent, giving probability $1/n$. In our setting $a_n$ can come arbitrarily close to one along a subsequence.

For comparison, Zb\u{a}ganu et al.\ \cite{zba} consider nonconvergence for functions of a common uniform input. Dombry, Ribatet and Stoev \cite{dom} study concurrence with continuous marginal laws under domain-of-attraction assumptions. Ottolini \cite{ott} analyzes univariate oscillations and ties under successive-tail hypotheses. We impose no regularity on the decay of the two tails.

\begin{theorem}\label{lower}
For every pair of laws as above, $\liminf_{n\to\infty}a_n=0$.
\end{theorem}
\begin{proof}
For a positive integer $k$, put $p=\Pr(X>k)$, $q=\Pr(Y>k)$, $u=\min(p,q)$ and $v=\max(p,q)$. If both maxima exceed $k$, a leader must exceed $k$ in both coordinates. Independence between rows gives the probabilities of missing a threshold, and independence within rows gives joint exceedance probability $pq$. A union bound yields
\[
   a_n\le (1-p)^n+(1-q)^n+npq\le2e^{-nu}+nuv .
\]
Since $0<u\le v<1$, take $n_k=\lceil\log(1/v)/u\rceil$. Then
\[
 0\le a_{n_k}\le 2v+v\log(1/v)+uv.
\]
As $k$ increases, $v$ tends to zero, so $n_k$ tends to infinity and the bound vanishes. Extract a strictly increasing subsequence if necessary.
\end{proof}

The proof also works with separate thresholds whenever each real-valued law has arbitrarily small positive strict upper tails. This holds if neither has an atom at its upper endpoint, by approaching the essential supremum from below. Conversely, if $X$ has a greatest value of mass $b>0$, choose the first index attaining the $Y$ maximum. The $X$ array is independent of that choice, so $a_n\ge b$ for every $n$. Thus infinite support alone would not suffice in broader formulations.

\section{The exact upper limit}
For positive integers $i,j$ let
\[
 h_{ij}=\Pr(X=i)\Pr(Y=j),\qquad
 r_{ij}=1-\Pr(X\le i)\Pr(Y\le j).
\]
These are the mass of the corner of a lower rectangle and the probability of falling outside it. In our setting $r_{ij}>0$. Define
\[
 R=\lim_{m\to\infty}\sup_{i,j\ge m}\frac{h_{ij}}{r_{ij}},
 \qquad G(d)=\frac{d}{(1+d)^{1+1/d}}\quad(0<d<\infty),
\]
with $G(0)=0$ and $G(\infty)=1$. The tail suprema decrease, so $R$ exists as an extended nonnegative number. Unequal levels are included.

\begin{theorem}\label{upper}
We have $\limsup_{n\to\infty}a_n=G(R)$. Consequently $a_n$ converges exactly when $R=0$, and then its limit is zero.
\end{theorem}

\subsection{Reduction to one corner}
A leader has value $(i,j)$ exactly when all rows lie in the rectangle and at least one equals its corner. The probability is
\[
 D_n(i,j)=(1-r_{ij})^n-(1-r_{ij}-h_{ij})^n .
\]
Different values are mutually exclusive. Summing gives a regrouping of the finite formula in \cite[Eq.~(5)]{rad}. The key estimate is
\begin{equation}\label{single}
  0\le a_n-\sup_{i,j\ge1}D_n(i,j)\longrightarrow0 .
\end{equation}

Fix $C>0$. For $n>C$ take $i$ least with $\Pr(X>i)\le C/n$ and $j$ least with $\Pr(Y>j)\le C/n$. Both tend to infinity for fixed $C$. Minimality gives $\Pr(X\ge i)>C/n$ and $\Pr(Y\ge j)>C/n$, including at level one.

The probability that either maximum is below its level is at most $2e^{-C}$. Otherwise a leader of a different value requires some row with $X>i,Y\ge j$ or $X\ge i,Y>j$. Independence within rows and a union bound give
\[
\begin{aligned}
 0\le a_n-\sup_{a,b\ge1}D_n(a,b)
 &\le a_n-D_n(i,j)\\
 &\le2e^{-C}+C\bigl(\Pr(Y\ge j)+\Pr(X\ge i)\bigr).
\end{aligned}
\]
Letting $n$ grow and then sending $C$ to infinity proves \eqref{single}.

\subsection{Optimization and attainment}
\begin{proof}[Proof of Theorem~\ref{upper}]
For $n\ge2$ and $0\le s\le1$, factor the difference of powers and use $0\le e^{-s}-(1-s)\le s^2/2$ to obtain
\[
 0\le e^{-ns}-(1-s)^n\le \tfrac12 ns^2 e^{-(n-1)s}\le 2/n .
\]
The final bound uses $x^2e^{-x}\le1$ at $x=ns/2$. Since $0\le r\le r+h\le1$, omitting indices, the error in replacing $D_n$ by the following expression is at most $4/n$ uniformly:
\[
 e^{-nr}(1-e^{-nh})=f(t,d),\qquad
 f(t,d)=e^{-t}(1-e^{-dt}),\quad t=nr,\quad d=h/r .
\]
For $d>0$ the derivative in $t$ is $e^{-t}((1+d)e^{-dt}-1)$. The maximum over $t\ge0$ occurs at $\log(1+d)/d$ and equals $G(d)$. This function is increasing since $f$ increases in $d$ for positive $t$. Its formula gives continuity including the two endpoint limits.

Fix $m$. If either index is below $m$, then $r\ge\min(\Pr(X\ge m),\Pr(Y\ge m))>0$, so these contributions vanish uniformly. For the remaining pairs $f$ is at most $G$ of the supremum of $h/r$ over $i,j\ge m$. By \eqref{single}, taking an upper limit in $n$ and then letting $m$ grow gives $\limsup a_n\le G(R)$.

For the reverse inequality take pairs $(i_k,j_k)$ with both indices at least $k$ and ratios $h_k/r_k$ tending to $R$. For finite $R$ approximate each eventually finite tail supremum within $1/k$. For infinite $R$ take ratios at least $k$. In both cases $r_k\to0$. For fixed $t>0$ put $n_k=\lceil t/r_k\rceil$. Then $n_k\to\infty$ and $n_kr_k\to t$. Since $a_{n_k}\ge D_{n_k}(i_k,j_k)$,
\[
 \limsup_{n\to\infty}a_n\ge
 \begin{cases}
 e^{-t}(1-e^{-Rt}) & R<\infty,\\
 e^{-t} & R=\infty .
 \end{cases}
\]
Taking the supremum over $t>0$ gives $G(R)$ in both cases. Theorem~\ref{lower} now gives the convergence criterion.
\end{proof}

\section{All possible subsequential limits}
\begin{corollary}
The set of subsequential limits is $[0,G(R)]$. Every interval $[0,b]$, $0\le b\le1$, occurs for a fixed pair of independent identically distributed coordinates.
\end{corollary}
\begin{proof}
Couple consecutive sample sizes by adding a row. To turn failure into success the last row must be the only leader index. By exchangeability this has probability at most $1/(n+1)$. To turn success into failure the last row must set a strict new maximum in at least one coordinate. Otherwise an old leader remains. Exchangeability and a union bound give
\[
 -\frac{2}{n+1}\le a_{n+1}-a_n\le\frac1{n+1}.
\]
Every value strictly between the lower and upper limits is crossed from below arbitrarily late, with overshoots tending to zero. Both endpoints are subsequential limits as well.

For equal marginal laws take a common survival sequence $S_0=1,S_1,S_2,\ldots$ decreasing strictly to zero. The masses $p_i=S_{i-1}-S_i$ are positive and sum to one. For $i<j$ we have $p_j\le S_i$ and $r_{ij}\ge S_i$, so $h_{ij}/r_{ij}\le p_i$. By symmetry all off-diagonal ratios vanish uniformly as the smaller index grows. Thus
\[
 R=\limsup_{k\to\infty}\frac{(S_{k-1}-S_k)^2}{2S_k-S_k^2}.
\]
For $R=0$ take $S_k=2^{-k}$. The numerator is $S_k^2$.

For any finite $L>0$ take $S_1=\min(1/2,L)$ and $S_k=S_{k-1}^2/(2L)$ for $k\ge2$. Successive ratios are at most $1/2$ and tend to zero. The numerator is asymptotic to $S_{k-1}^2=2LS_k$, giving $R=L$.

Finally take $S_k=2^{-3^k}$ for $k\ge1$. Then $S_k=S_{k-1}^3$ for $k\ge2$ and the ratio diverges. For this fixed law the lower limit is zero and the upper limit is one. Continuity of $G$ gives the full range.
\end{proof}

\section*{Authorship and disclosures}
Joshua Wicoff directed the research and approved public release. OpenAI's GPT Astra generated the proofs and manuscript and performed the mathematical checks, including a separate AI review. No independent human verification of the proofs is claimed. The author received no external funding and declares no competing interests.


\small
\begin{thebibliography}{9}
\bibitem{dom} C. Dombry, M. Ribatet, S. Stoev, Probabilities of concurrent extremes, \href{https://arxiv.org/abs/1503.05748}{arXiv:1503.05748}.
\bibitem{ott} A. Ottolini, Oscillations for order statistics of some discrete processes, \href{https://arxiv.org/abs/2010.09071}{arXiv:2010.09071}.
\bibitem{rad} A. M. R\u{a}ducan, C. Z. R\u{a}dulescu, M. R\u{a}dulescu, G. Zb\u{a}ganu, On the probability of finding extremes in a random set, \href{https://doi.org/10.3390/math10101623}{\emph{Mathematics} \textbf{10} (2022) 1623}.
\bibitem{zba} G. Zb\u{a}ganu, A. M. R\u{a}ducan, M. R\u{a}dulescu, Computing probabilities of finding extremes in a random set, \href{https://doi.org/10.3390/math13193074}{\emph{Mathematics} \textbf{13} (2025) 3074}.
\end{thebibliography}
\end{document}